\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,amsthm}
\usepackage{txfonts}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{parenleftBig}{0028}
  \pdfglyphtounicode{parenrightBig}{0029}
\fi
\usepackage{booktabs,array,enumitem,microtype,needspace}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbigg}{0028}
  \pdfglyphtounicode{parenrightbigg}{0029}
  \pdfglyphtounicode{bracketleftbig}{005B}
  \pdfglyphtounicode{bracketrightbig}{005D}
  \pdfglyphtounicode{vextenddouble}{2016}
  \pdfglyphtounicode{braceleftbig}{007B}
  \pdfglyphtounicode{bracerightbig}{007D}
  \pdfglyphtounicode{bracelefttp}{23A7}
  \pdfglyphtounicode{braceleftmid}{23A8}
  \pdfglyphtounicode{braceleftbt}{23A9}
  \pdfglyphtounicode{braceex}{23AA}
  \pdfglyphtounicode{ceilingleftBigg}{2308}
  \pdfglyphtounicode{ceilingrightBigg}{2309}
  \pdfglyphtounicode{nequal}{2260}
  \pdfglyphtounicode{summationtext}{2211}
  \pdfglyphtounicode{summationdisplay}{2211}
  \pdfglyphtounicode{productdisplay}{220F}
  \pdfglyphtounicode{unionsqdisplay}{2A06}
\fi

\usepackage{tikz}
\definecolor{deep}{RGB}{18,78,95}
\definecolor{accent}{RGB}{0,116,105}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Discovery costs for orbit reconstruction}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Discovery Costs for Orbit Reconstruction with Adversarial Errors},
  pdfkeywords={permutation groups, adaptive queries, adversarial errors, relational complexity, partitions}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\lead}[1]{\par\smallskip\Needspace{3\baselineskip}\noindent{\bfseries #1.}\enspace}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\newcommand{\Om}{\Omega}
\newcommand{\st}[1]{G_{(#1)}}
\newcommand{\sig}{\sigma_{r,b,d}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Wref}{W^{\mathrm{ref}}_S}
\newcommand{\hJ}{h_J}
\begin{document}
\title{Discovery Costs for Orbit Reconstruction\\with Adversarial Errors}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
How much more does it cost to discover an orbit than to certify a proposed one? A finite group acts simultaneously on the letters of a word of length $n$. Each query reads the joint orbit on $b$ chosen positions. Suppose these windows separate global orbits and an adversary may falsify up to $e$ answers. For fixed $e\ge1$, a proposed orbit has a one-sided certificate of length $(e+1)n/b+O(1)$. The optimal deterministic adaptive recovery cost is $((e+1)/b+\beta_e)n+o(n)$. The excess $\beta_e$ vanishes exactly when the point stabilizers coincide. Otherwise it stays bounded away from zero for $b\le 2H$ and has order $1/(e+1)$ for $b>2H$, where $H$ is the height of the action. An integer covering formula gives the coefficient at each budget. A single-window test decides when a support contributes zero limiting excess. For independent regular actions with a fixed marker we determine the coefficient at every positive budget. For one factor and pair queries we also give exact finite-length formulas for certification and detection along truthful paths.
\end{abstract}


\section{How much does discovery cost?}\label{sec:intro}

Suppose a pair query tells whether two hidden bits agree. The task is to recover the bits up to simultaneous complementation. Now allow a third symbol, a visible blank which complementation fixes. The locations of the blanks are initially unknown. A queried pair reports which positions are blank and, if both are bits, whether they agree. If at most one answer is false, the two problems require respectively $n+o(n)$ and $5n/4+o(n)$ pair queries in the worst case. For either alphabet a specified orbit can be certified on a truthful transcript in $n+O(1)$ calls. The difference arises when a query encounters a single bit among blanks. It discovers where the bit is, but gives no comparison that could detect a flip of that bit.

The example raises two questions. Which symmetries make discovery more costly than certification? When can larger windows make that excess vanish as the error budget grows?

\subsection{Model and statement}

A finite group $G$ acts on a finite alphabet $\Om$ of size $\nu\ge2$. Write $[n]=\{1,\ldots,n\}$ and $[x]$ for the orbit of $x\in\Om^n$ under the diagonal action, so that $[x]=\{(gx_1,\ldots,gx_n):g\in G\}$. Positions are labeled and the type of a letter $a$ means its orbit $Ga$. A call on a window $I\subseteq[n]$ of size $b$ returns $[x_I]$, with the entries indexed by $I$. The same group element acts on all entries in this window. All of $\Om^n$ is allowed. Neither the types nor the set of letters used are supplied in advance. We fix the action and $b$ throughout, with $n\ge b\ge1$.

Assume that for every $n\ge b$ equality of all window answers implies equality of global orbits. This is necessary even for error-free recovery. Smaller windows can be read by padding with distinct additional positions and restricting the answer. A deterministic adaptive strategy must return $[x]$ for every $x$, despite at most $e$ arbitrary answer substitutions in the entire interaction. Queries may repeat, and a false answer costs one error each time it occurs. Denote the minimum worst-case number of calls by $Q_e(n)$. Only calls are charged. Invalid answers, if allowed, can all be treated as one extra symbol. Replacing that symbol by a fixed valid answer never increases the number of errors.

Let $\st{S}$ be the pointwise stabilizer of $S\subseteq\Om$, and write $G_a$ for the stabilizer of a single letter. Following Gill, Lodà and Spiga \cite{GLS}, set
\[
 H=\max\{|S|:\ \st{S\setminus\{a\}}\supsetneq\st{S}\text{ for each }a\in S\}.
\]
A set satisfying this strict-inclusion condition is called independent. Equivalently, for each of its letters some group element moves that letter while fixing every other letter of the set. In particular every $S$ contains a subset of size at most $H$ with the same pointwise stabilizer, by taking an inclusion-minimal one. We use equality of stabilizers as subgroups of $G$, a stronger condition than conjugacy.

\begin{theorem}[Discovery cost]\label{th:main}
For every integer $e\ge0$ define
\[
  \alpha_e=\lim_{n\to\infty}\frac{Q_e(n)}{n},\qquad
  \beta_e=\alpha_e-\frac{e+1}{b}.
\]
The limit exists, and the sequence $\beta_e$ is nonnegative and nonincreasing. For positive budgets the classification is as follows.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Condition & Each fixed $e\ge1$ & As $e\to\infty$\\
\midrule
All $G_a$ equal & $\beta_e=0$ & $0$\\
Some $G_a\ne G_c$, $b\le 2H$ & $\beta_e\ge 1/b^2$ & positive limit\\
Some $G_a\ne G_c$, $b>2H$ & $\beta_e>0$ & $\Theta((e+1)^{-1})$\\
\bottomrule
\end{tabular}
\end{center}
\end{theorem}

To interpret the subtraction, put $d=e+1$. For a list $J$ of calls, let
\[
 \hJ(x,y)=\#\{I\text{ in }J:[x_I]\ne[y_I]\},
 \qquad
 \tau_d(x)=\min\{|J|:\hJ(x,y)\ge d\ \text{whenever }[y]\ne[x]\}.
\]
Occurrences count separately. A list for $\tau_d(x)$ may depend on the proposed orbit. It rules out every alternative with at most $e$ lies when all answers agree with $x$. This is a one-sided certificate. Correcting errors in an arbitrary received list is a different requirement. For $d\ge2$, Proposition~\ref{prop:certificate} gives $\tau_d(x)=dn/b+O_{b,\nu}(d)$ uniformly in $x$. Consequently
\begin{equation}\label{eq:meaning}
 \beta_e=\lim_{n\to\infty}\frac{Q_e(n)-\max_{x\in\Om^n}\tau_{e+1}(x)}{n},
 \qquad e\ge1 .
\end{equation} The restriction $e\ge1$ matters. With truthful pair queries and two complementary symbols, a certificate is a connected graph and costs $n-1$.

\subsection{A family with an exact coefficient}

Let $F_1,\ldots,F_r$ be nontrivial finite groups, $r\ge1$. Consider
\begin{equation}\label{eq:product}
 \Om=\{0\}\sqcup\bigsqcup_{j=1}^r(\{j\}\times F_j),\qquad
 G=\prod_{j=1}^r F_j.
\end{equation}
The action fixes $0$ and multiplies the second entry on the left by the corresponding factor. A call gives all types and, for positions $i,l$ carrying $(j,g_i),(j,g_l)$ of the same nonzero type, the relative element $g_i^{-1}g_l$. These data characterize its orbit. Pair queries suffice for separation. The height is $r$, since an independent set contains at most one letter per nonzero type and excludes $0$, and all such choices are independent.

\begin{theorem}[Independent regular factors]\label{th:product}
For \eqref{eq:product}, $b\ge2$ and fixed $d=e+1\ge2$, put
\[
 \sig=\min\left\{1,\frac{r}{b+(b-2r)_+d/2}\right\},\qquad u_+=\max\{u,0\}.
\]
Then
\begin{equation}\label{eq:exact}
 Q_e(n)=\frac{d+\sig}{b}\,n+O_{r,b,d}(\sqrt n),\qquad
 \beta_e=\frac{\sig}{b}.
\end{equation}
In particular $\beta_e=1/b$ for $b\le r$, and $\beta_e=r/b^2$ for $r<b\le2r$. For $b>2r$,
\[
 \lim_{e\to\infty}(e+1)\beta_e=\frac{2r}{b(b-2r)}.
\]
\end{theorem}

For the bit with a blank ($r=1$, $F_1=C_2$), the excess is $1/4$ for pairs, but $2/[3(d+6)]$ for triples. A triple can carry a comparison of two previously seen bits while also examining a new position. For $r$ independent types, reserving one such pair per type uses $2r$ slots. Theorem~\ref{th:main} shows how this count extends to actions with dependencies among letters.

\subsection{Relation to earlier work}

The separation assumption is the local-to-global criterion of relational complexity \cite{Cherlin,GLS}. For completeness, $b\ge H+1$ suffices \cite[Lemma 2.1]{GLS}. Choose an inclusion-minimal subset of the letters in $x$ with the same pointwise stabilizer as the full set of letters in $x$. Mark one occurrence of each chosen letter and align a competitor on the marked positions. On adding any one further position, local agreement gives a group element fixing the selected letters and hence every letter of $x$. The competitor agrees everywhere. In particular the wide-window case in Theorem~\ref{th:main} always satisfies separation.

For the natural action of $S_k$, the answer is the induced partition of the queried set. This is the strong subset oracle studied in the noiseless round-complexity setting by Black, Mazumdar and Saha \cite{BMS}. With $b=2$ it is the same-cluster oracle. DePavia, Medrano Mart\'in del Campo and Tani \cite{DMT23,DMT24} study bounded adversarial errors in that model. The preprint \cite[Theorem 1, Eq.~(1)]{DMT23} states a lower bound for exactly $k$ classes with a stronger leading coefficient for $k\ge3$ than our general estimate. Section~\ref{sec:partition} proves that coefficient directly for at most $k$ classes.

For binary pair comparisons without a marker, the majority game with lies is particularly close. The goal there is to find a majority element or declare a tie. The strategy in the proof of \cite[Theorem 4]{BMG}, for at least two allowed lies, also corrects the comparisons and relates all binary labels. Its leading term is $(e+1)n/2$. Both the binary baseline and the use of cycles to check relative labels thus have precedents. Restricted membership queries in search games with lies \cite{Pelc,Fraknoi} can yield a similar leading term when the target is a single marked element.

Within a regular orbit the relative elements in \eqref{eq:product} are group synchronization data. Propagation along connected comparisons and consistency around cycles are standard in that setting \cite{LS}. A separate global offset for each community also occurs in joint clustering and synchronization \cite{FZ}. Here a queried position reveals its type, the strategy chooses the windows, and the error bound is imposed on the entire adaptive transcript. The extra cost comes from learning where informative comparisons can be made.

Our focus is the dependence of the excess on the action. Section~\ref{sec:paths} reduces noisy recovery to distances along truthful paths. Section~\ref{sec:cover} expresses the coefficient by integer covers on ordinary trees. Section~\ref{sec:loss} identifies the limiting excess and localizes it to supports. Sections~\ref{sec:bounds} and~\ref{sec:construction} prove the classification and the exact formula. Section~\ref{sec:joint} treats growing budgets. Section~\ref{sec:checks} gives finite-length formulas and an example in which the three costs are $6$, $7$ and $8$.

\section{Truthful paths and the certificate rate}\label{sec:paths}

An ordinary tree identifies the orbit for every truthful input. Let $J_T(x)$ be the list of windows on the path of $x$ in this tree. Write $D_d(n)$ for the least worst-case depth of an ordinary tree satisfying
\begin{equation}\label{eq:dpath}
 h_{J_T(x)}(x,y)\ge d \quad\text{for every ordered pair with } [y]\ne[x].
\end{equation}
We call $D_d$ the truthful-path cost. Both words are evaluated on the list chosen for $x$, even when their paths diverge. We may prune all branches with no truthful input. A path can continue past the first time it identifies its input.

\begin{center}
\begin{tabular}{@{}llp{.53\linewidth}@{}}
\toprule
Cost & Information at the start & Required guarantee\\
\midrule
$\tau_d(x)$ & Proposed orbit & On its predicted list all alternatives differ at least $d$ times.\\[2pt]
$D_d(n)$ & Unknown orbit & For every truthful input the chosen path is a certificate of distance $d$.\\[2pt]
$Q_{d-1}(n)$ & Unknown orbit & Recover the orbit even when up to $d-1$ answers on the actual path are false.\\
\bottomrule
\end{tabular}
\end{center}

\lead{Joining blocks}
A representative set for a word consists of one position for each distinct letter. An orbit specifies the equality classes and hence determines which sets are eligible. We can read the joint orbit of two representative sets in at most
\[
 K=\max\{1,\tbinom{2\nu}{b}\}
\]
calls, by reading all windows in their union or padding once if it has size below $b$. The joint orbit and the two local equality patterns determine the orbit of the concatenation. Retain one representative per new class and continue. When joining at least two blocks we also obtain a stronger fact. Agreement on all joining calls forces agreement up to one group element on \emph{all original representative positions}, including those later discarded. Indeed each discarded representative is known from a joining call to equal its retained replacement, an equality that also holds for any agreeing word. Induction keeps the joint orbit on retained representatives and all these equalities. No assumption about the nonrepresentatives is needed. The same method, adjoining one position at a time, gives ordinary reconstruction in $O_{b,\nu}(n)$ calls.

\begin{proposition}[Path formula]\label{prop:path}
For fixed $d=e+1\ge1$,
\begin{equation}\label{eq:path}
 \lim_{n\to\infty}Q_e(n)/n=\lim_{n\to\infty}D_d(n)/n
   =\inf_{m\ge b}\frac{D_d(m)+dK}{m}.
\end{equation}
If $D_d(m)\le am+C$ for all $m\ge b$, then $Q_e(n)\le an+O(\sqrt n)$ for fixed parameters.
\end{proposition}
\begin{proof}
A competing input with at most $e$ differences in \eqref{eq:dpath} could imitate the entire truthful transcript. Thus $\max_x\tau_d(x)\le D_d(n)\le Q_e(n)$.

Partition the positions into blocks of size $m$, enlarging the last to absorb any remainder. Use an optimal tree for \eqref{eq:dpath} in each block and repeat every joining call $d$ times. A competitor with fewer than $d$ differences has the same orbit in every block and agrees on the joins. Thus it is globally equivalent. The enlarged block contributes a bounded cost at fixed $m,d$. Hence $\limsup_n D_d(n)/n\le (D_d(m)+dK)/m$ for each $m$. Taking the infimum and comparing it to the lower limit along $m=n$ proves the second equality.

For actual errors, simulate the local trees only on their truthful branches and reject a block immediately if its transcript ceases to be a possible truthful prefix. An accepted leaf is correct by \eqref{eq:dpath} applied to the leaf word and the actual input. Indeed a wrong accepted leaf would require the adversary to change at least $d$ replies in that block. Every rejection uses an error. Rebuild the at most $e$ rejected blocks using ordinary linear reconstruction with $2e+1$ repetitions and majority on each call. Use the same protection for all joins. This gives
\[
 \limsup_n Q_e(n)/n\le (D_d(m)+(2e+1)K)/m.
\]
Let $m$ tend to infinity. For the quantitative claim take $m=\lceil\sqrt n\rceil$ for sufficiently large $n$. The overhead is $O(n/m+m)$, including all rejected blocks.
\end{proof}

If $b=1$, separation forces a trivial action, since two letters in one orbit could otherwise give the same unary data on an equal and an unequal pair. Then $D_d(n)=dn$ by single substitutions and repetition. For $b=1$ also $U_d(m)=dm+O_\nu(d)$ in Section~\ref{sec:cover}. All nonrepresentative positions need $d$ total readings and requests, and $dm$ readings suffice. All losses in Section~\ref{sec:loss} are zero. We take $b\ge2$ in the remaining constructions unless stated otherwise.

\subsection{A connection construction with uniform overhead}

Regard a call as joining all the specified positions in it. Padding can be ignored. Deleting a call removes all connections supplied by that occurrence. A layer is a collection of calls covering each position in the construction once.

\begin{lemma}\label{lem:layer}
For $N\ge1$ designated positions and $d\ge2$, at most $dN/b+O_b(d)$ calls suffice to keep them connected after deletion of any fewer than $d$ calls. They can also be joined to a specified representative at the same asymptotic cost.
\end{lemma}
\begin{proof}
Take the largest odd $M$ with $bM\le N$. If there is no such $M\ge3$, use $d$ copies of each edge of a star. Otherwise arrange $bM$ positions in columns $0,\ldots,b-1$ with rows in $\Z/M\Z$. A layer of shift $p$ has one window per row $i$, using row $i+p$ in column $1$ and row $i$ elsewhere. Use $\lfloor d/2\rfloor$ copies each of shifts $0$ and $1$, and one shift $2$ if $d$ is odd.

At least one layer survives intact. Its shift has multiplicity at most $\lfloor d/2\rfloor$. Some layer of a different shift loses at most one call, since otherwise at least $2\lceil d/2\rceil$ calls would be lost. In the bipartite intersection graph of the two layers, columns $0$ and $1$ give a cycle through all $2M$ windows. A two-edge step changes the row by the shift difference, a unit modulo odd $M$ since its absolute value is $1$ or $2$. The cycle stays connected on removal of one node. The intact layer covers all positions. Tie each of the fewer than $2b$ unused positions, and the representative if needed, to one core position by $d$ padded pair calls.
\end{proof}

\begin{proposition}[Known orbit]\label{prop:certificate}
For every $x$ and $d\ge2$,
\[
 d(n-\nu)/b\le\tau_d(x)\le dn/b+O_{b,\nu}(d).
\]
The lower bound holds also at $d=1$. If the point stabilizers coincide, then $D_d(n)=dn/b+O_{b,\nu}(d)$ for $d\ge2$.
\end{proposition}
\begin{proof}
Any position whose letter is repeated must occur at least $d$ times, since changing it alters equality with another position. There are at most $\nu$ exceptions. For a known word apply Lemma~\ref{lem:layer} within each equality class and read the joint orbit of the representatives by repeating each required call $d$ times. After removing the differing calls of any competitor with fewer than $d$ differences, the surviving connections force all within-class equalities, and the representatives force the global orbit.

If all point stabilizers coincide, their common value is the kernel. Apply the lemma directly to all positions without knowing $x$. On any surviving window agreement gives a group element sending its entries to those of the competitor. Elements for overlapping windows agree modulo the kernel because they agree on one letter. Connectivity gives one common element. A fixed list read as a tree now gives the upper bound.
\end{proof}

\section{An integer cover on ordinary trees}\label{sec:cover}

A distance requirement can be expensive to enforce inside a short block. We price additional checks one position at a time and then show that this price is attainable by sharing calls across blocks.

At a leaf with orbit $[x]$ and list $J$, choose a representative set $A$ and let $a(i)\in A$ represent $x_i$. For competitors with $[y_A]=[x_A]$ put
\[
 B_A(x,y)=\{i:y_i\ne y_{a(i)}\}.
\]
After aligning the representatives this is exactly the set of changed positions. It is independent of the choice of alignment and nonempty when $[y]\ne[x]$. Define
\begin{align}
 \rho_d(x,J)&=\min_{A,c}\sum_{i=1}^m c_i,\qquad
 c_i\in\{0,\ldots,d\},\quad c_i=0\ (i\in A),\notag\\
 &\hspace{5mm}\text{subject to}\quad
 \hJ(x,y)+\sum_{i\in B_A(x,y)}c_i\ge d
   \quad([y_A]=[x_A],\ [y]\ne[x]),\label{eq:cover}\\
 U_d(m)&=\min_T\max_x\bigl\{|J_T(x)|+\rho_d(x,J_T(x))/b\bigr\},\notag
\end{align}
where $T$ ranges over ordinary identification trees. Each unit of $c_i$ requests a check of position $i$.

\begin{theorem}[Cover formula]\label{th:cover}
For every fixed $d\ge1$,
\[
 \alpha_{d-1}=\lim_{m\to\infty}\frac{U_d(m)}m
      =\inf_{m\ge b}\frac{U_d(m)+dK}{m}.
\]
For a given $m$ the minimization may use a single finite family of trees independent of $d$.
\end{theorem}
\begin{proof}
A node allowing just one truthful branch can be suppressed. At each affected leaf add one request, capped at $d$, for each nonrepresentative in the deleted call. If a competitor loses a difference it changes at least one such position, since a window disjoint from $B_A$ agrees after alignment. A capped request suffices on its own. The cost does not increase. Every remaining internal node splits its candidate set, so the remaining depth is less than the number of global orbits. There are only finitely many such trees for fixed $m$. A tree for $D_d$ with zero requests shows $U_d\le D_d$.

Fix $m$ and take $n\ge2m$. As in Proposition~\ref{prop:path}, use ordinary blocks of size $m$ and at most one enlarged block. Use a minimizing tree and cover on every ordinary block. Read every window of the enlarged block $d$ times and give it zero requests. Join the sets chosen by the covers and any representative set of the enlarged block, repeating each joining call $d$ times. The truthful transcript now determines a joint labeling up to the action.

\lead{Packing requests}
Group requests by their letter in this joint labeling. Pack $b$ requests of one letter from distinct blocks in a call, forbidding any pair of blocks to meet a second time in these packed calls, even for a different letter. Maintain a graph on the blocks joining pairs that have met. Its degree is at most $\Delta=md(b-1)$, since each block makes at most $md$ requests. If more than $(b-1)(1+\Delta)$ blocks still request a given letter, greedily choosing a block and excluding its closed neighborhood gives $b$ pairwise nonadjacent blocks. When this stops, at most $md(b-1)(1+\Delta)$ requests of that letter remain. Compare each directly to its local representative, using padding. Thus the rounding overhead is bounded independently of $n$.

\lead{Simultaneous changes}
Suppose a competitor produces fewer than $d$ differences. The joins permit a single alignment on all local representatives. In any block with unchanged orbit, each position still equals its local representative, so the block agrees pointwise. If all blocks agree, the global orbit is unchanged. Let $q\ge1$ blocks change orbit. Each gives at least one difference on its ordinary path. In one changed block let $h$ be this count. The block cannot be the enlarged one. By \eqref{eq:cover} at least $d-h$ requests come from changed positions there, in distinct calls because a packed call takes at most one request from a block. A direct check differs. A packed check differs whenever all its other blocks are unchanged, since the original entries were equal. At most $q-1$ of these calls can meet another changed block. Counting ordinary and additional calls separately gives at least
\[
 h+(q-1)+(d-h)-(q-1)=d
\]
differences, a contradiction.

This constructs a tree for \eqref{eq:dpath} of cost at most $\lfloor n/m\rfloor(U_d(m)+dK)+O_{m,b,\nu,d}(1)$. Apply Proposition~\ref{prop:path} and then $U_d\le D_d$ to obtain both equalities.
\end{proof}

\begin{corollary}\label{cor:step}
For every $e\ge0$, $0\le\alpha_{e+1}-\alpha_e\le 1/b$. In particular $\beta_e$ decreases weakly to a nonnegative limit.
\end{corollary}
\begin{proof}
Monotonicity of $Q_e$ gives the first inequality. At every leaf of a $D_d$ tree add one request for each nonrepresentative. Every competing word in \eqref{eq:cover} changes some such position, giving $U_{d+1}(m)\le D_d(m)+m/b$. Pass to the limit and use Proposition~\ref{prop:certificate}.
\end{proof}

The cover formula separates a finite optimization at each size from the limit over sizes. It gives no general stopping criterion for that limit.

\section{What persists when the error budget grows?}\label{sec:loss}

For a list $J$ let $x^{i\to a}$ denote replacement of $x_i$ by $a$. Define
\[
 u_i(x,J)=\min_{a\ne x_i} \hJ(x,x^{i\to a}),\qquad
 L(x,J)=b|J|-\sum_i u_i(x,J).
\]
We allow replacements even if the resulting word is equivalent to $x$. The contribution of $i$ to $L$ is the largest number of its occurrences invisible to a \emph{single} replacement at $i$. Different windows need not hide the same replacement. For lists $J,J'$ on the same word, each fixed replacement incurs the sum of its two discrepancy counts. Minimizing gives
\[
 u_i(x,JJ')\ge u_i(x,J)+u_i(x,J'),\qquad
 L(x,JJ')\le L(x,J)+L(x,J').
\]
This applies to overlapping sets of positions by ignoring unused coordinates. Loss is invariant under relabeling by $G$ and nondecreasing under addition of calls.

Put $W(m)=\min_T\max_x L(x,J_T(x))$ over ordinary trees. Suppressing nonbranching nodes is harmless. We first give an estimate that allows us to withhold credit for some calls.

\begin{lemma}[Partial credit]\label{lem:credit}
Suppose an ordinary tree on $m\ge b$ positions assigns to each path $J$ numbers $0\le v_i\le\min\{u_i(x,J),d/2\}$ which are integers. If $b|J|-\sum_i v_i\le C$ on every path, then
\[
 \beta_{d-1}\le (C+bK)/(bm).
\]
\end{lemma}
\begin{proof}
Build an ordinary tree on $N$ positions from copies of this tree and ordinary joins. Use a bounded-size exceptional block for a remainder as before. Keep the assigned credits on complete blocks and set them to zero on the exceptional one. At the global leaf choose one representative per letter. Put zero requests on the representatives and $c_i=d-v_i$ elsewhere. If an aligned competitor changes only one position $i$, its local path gives at least $v_i$ differences. If it changes two or more, the requests alone sum to at least $d$. Thus \eqref{eq:cover} holds. Charging $d-v_i$ even at representatives for an upper bound gives
\[
 bU_d(N)\le dN+\lfloor N/m\rfloor(C+bK)+O_{m,b,\nu,d}(1).
\]
Divide by $bN$ and apply Theorem~\ref{th:cover}.
\end{proof}

\begin{theorem}[Limiting loss]\label{th:loss}
The limiting excess is given by
\begin{equation}\label{eq:gamma}
 b\lim_{e\to\infty}\beta_e=\gamma:=\lim_{m\to\infty}\frac{W(m)}m
       =\inf_{m\ge b}\frac{W(m)+bK}{m}.
\end{equation}
\end{theorem}
\begin{proof}
Ordinary block reconstruction and subadditivity charge at most $bK$ loss per join. The same upper and lower limit argument as in \eqref{eq:path} gives the last equality. On a distance-$d$ path every position with a repeated letter has $u_i\ge d$, whence $W(n)\le bD_d(n)-d(n-\nu)$. Thus $\gamma\le b\beta_{d-1}$.

Conversely fix $m$ and an optimal tree for $W(m)$ without a repeated window on any path. No position occurs more than $\binom{m-1}{b-1}$ times. For $d$ at least twice this bound, Lemma~\ref{lem:credit} applies with $v_i=u_i$. First let $d$ tend to infinity, then take the infimum over $m$.
\end{proof}

\subsection{Localization to actual supports}

For $\varnothing\ne S\subseteq\Om$, provide $b$ labeled reference positions for each letter in $S$, all fixed to that letter. A reference tree with $m$ unknown positions must recover the joint orbit relative to these references for \emph{all} inputs in $\Om^m$. Define $\Wref(m)$ by minimizing the maximum loss only over inputs in $S^m$. Charge the loss on the full list of positions, references included. In the definition of $u_i$ even a reference can be changed hypothetically. This convention is needed when an actual old position serves as a reference.

\begin{proposition}\label{prop:support}
For each nonempty $S$, $\gamma_S=\lim_{m\to\infty}\Wref(m)/m=\inf_{m\ge1}\Wref(m)/m$ exists. Moreover
\[
 \gamma=\max_{\varnothing\ne S\subseteq\Om}\gamma_S.
\]
\end{proposition}
\begin{proof}
Concatenate two reference trees using the same references. On $S$ each new position is labeled by equality to a reference. If either block has a letter outside $S$, its joint orbit with the references detects this, and one can query every window of the combined instance. This fallback is never charged on $S$. Subadditivity of loss gives subadditivity of $\Wref$ and the limit formula. Conversely one can ignore references, run a tree for $W(m)$, then join the representatives to one reference per letter of $S$. Thus $\Wref(m)\le W(m)+bK$ for $m\ge b$ and $\gamma_S\le\gamma$.

For the reverse bound choose $m\ge b$ large enough that every $\Wref(m)/m$ is at most $\max_S\gamma_S+\varepsilon$. Recover an initial $b\nu$ positions for large $n$, and choose labels in the recovered orbit. Let $S$ consist of the letters now occurring at least $b$ times, a nonempty set. Use actual old positions as references on each successive block of $m$ new positions. Interpret the new letters after any group element carrying the old word to its chosen labeling. Their quotients fix all old labels pointwise. Hence all such choices agree on how to test membership in $S$ and identify its members. If all new letters belong to $S$, their labels are determined. Otherwise join the new block to all old representatives by exhaustive queries on at most $m+\nu$ positions. Pick consistent labels again and update $S$ after each block.

Every exceptional block increases $\sum_{a\in\Om}\min\{b,\#\text{ old occurrences of }a\}$ by at least one. A global relabeling preserves this sum and all previous losses. Hence there are at most $b\nu$ such blocks. Initialization, exceptions and the final remainder have bounded total cost for fixed $m$. On the other blocks evaluate each loss on the same underlying word, using relabeling invariance. Subadditivity, including the shared positions, bounds the full loss by $n(\max_S\gamma_S+\varepsilon)+O_{m,b,\nu}(1)$. Divide by $n$, pass to the limit and let $\varepsilon$ tend to zero.
\end{proof}

\subsection{A finite test for zero loss on a support}

Although the value of $\gamma_S$ is defined by an infimum over all block lengths, its vanishing has a test on just one window. For a list $R$ of letters let $\st{R}$ fix all entries, and let $R^{-i}$ omit entry $i$. Repetitions refer to different positions.

\begin{proposition}\label{prop:zero}
For $b\ge2$, $\gamma_S=0$ if and only if at least one of the following holds.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item All $G_a$ for $a\in S$ coincide.
\item There is an $R\in S^{b-1}$ such that $\st{R^{-i}}=\st{S}$ for every $i$.
\end{enumerate}
If both fail then $\gamma_S\ge 1/[b(\nu-1)]$.
\end{proposition}
\begin{proof}
Say a window detects all substitutions if changing any one of its letters to any other letter of $\Om$ changes its orbit. This says that the stabilizer of the remaining entries fixes the omitted letter, for every slot.

First ask whether there exists $R\in S^{b-1}$ such that $(R,a)$ detects all substitutions for every $a\in S$. Either condition suffices. Under (i) any nonempty list from $S$ has the common stabilizer. Under (ii) even deleting a reference leaves enough letters to fix $S$. Conversely, for such an $R$ the last slot gives $\st{R}=\st{S}$. If $b=2$, deleting the reference shows each $G_a$ fixes the reference, giving (i). If $b\ge3$, for each $i$ take $a$ to repeat a surviving entry of $R^{-i}$. Detection at $i$ gives $\st{R^{-i}}=\st{R}$, as in (ii).

When $R$ exists, use these references with one unknown position at a time. Every answer consistent with a letter of $S$ determines that letter uniquely, even among $\Om$. On any other answer recover the whole instance by exhaustive queries. On $S^m$ only the first kind of call occurs, with zero loss.

If no such $R$ exists, answer a reference tree on demand. In each window containing fresh unknown positions, assign all but one of them arbitrary letters of $S$. The other $b-1$ entries now form a list $R$. Choose the final letter in $S$ so that some substitution in the window is invisible, possibly at an old position. Every unknown position must be reached, since changing an unread entry can break its equality with a reference. There are at least $m/b$ such calls. Charge one invisible occurrence per call to a position and a replacement letter. At each position the largest count for a single replacement is at least the total charged there divided by $\nu-1$. Summing proves the claimed lower bound.
\end{proof}

This explains the factor two. For $b>2H$ we may double a minimal subset of $S$ with the same pointwise stabilizer and fill the unused reference slots arbitrarily from $S$. Conversely, for an independent $S$ of size $H\ge2$, condition (i) fails and (ii) requires two occurrences of every letter of $S$. When $H=1$ and stabilizers differ, a pair of letters with different stabilizers already fails the test for $b=2$. These observations locate the threshold. The next section quantifies the loss at finite budgets.

\section{The stabilizer criterion and the width threshold}\label{sec:bounds}

The lower bounds use adversaries that answer truthfully while assigning letters on demand. A slot means one occurrence of a position in a call. We first count the slots spent on discovering a new letter, allowing the strategy to reuse old positions arbitrarily often.

\begin{lemma}[A fixed letter and independent moves]\label{lem:lower}
Let $r\ge1$ and $d\ge1$. Suppose $a,c_1,\ldots,c_r$ are distinct and for every $j$ some $g_j$ fixes $a$ and the other $c_i$ but moves $c_j$. With $\sig$ as in Theorem~\ref{th:product},
\[
 D_d(n)\ge (d+\sig)n/b-O_{r,b,d}(1).
\]
\end{lemma}
\begin{proof}
Preassign two positions to each of these $r+1$ letters and call them old. We may assume $n\ge2(r+1)$. When a window contains $f$ unassigned positions, use as many distinct $c_j$ absent from the old part of the window as possible, once each. Assign $a$ to the rest. All assignments are permanent. No position can remain unassigned at a leaf, since giving it $a$ and then changing it would alter an equality without altering the transcript. Thus $\sum f=n-2(r+1)$.

Let $s$ count slots whose letter $c_j$ occurs just once in the window, and $p$ the slots of all $c_j$ occurring at least twice. The latter slots are old, because each newly assigned $c_j$ is distinct from the old letters and from the other new $c_i$. Write $\ell=\sum s$ and $R=b|J|-dn$ for the final path. At a position carrying $c_j$, changing it to $g_j c_j$ is invisible in every window where no other entry equals $c_j$. Indeed $g_j$ realizes the change on the whole window. This replacement changes the global equality pattern by the preassigned duplicates. Each such position therefore needs at least $d$ repeated-letter slots, while each $a$ position needs at least $d$ slots. Every newly assigned $c_j$ consumes a singleton slot. Consequently
\begin{equation}\label{eq:resource}
 \ell\le R,\qquad \sum p\le d(\ell+2r)+R-\ell\le dR+2rd .
\end{equation}
Here the middle bound allocates $d$ slots to each of at most $\ell+2r$ positions with letters among the $c_j$, then allows all spare slots beyond the mandatory $dn+\ell$.

If $b\le r$, there are always enough absent letters and $s\ge f$. For $b>r$ we have
\begin{equation}\label{eq:slots}
 f\le\frac br s+\frac{(b-2r)_+}{2r}p .
\end{equation}
When the fresh positions are exhausted first, $s\ge f$ suffices. Otherwise all $r$ letters are present. If $w$ of them are repeated, $s=r-w$, $p\ge2w$ and $f\le b-2w$. The right side of \eqref{eq:slots} is at least $b-bw/r$ for $b\le2r$, and at least $b-2w$ for $b>2r$. Both bounds suffice. Summing and applying \eqref{eq:resource} gives
\[
 n\le \frac{b+(b-2r)_+d/2}{r}\,R+O_{r,b,d}(1)
\]
in the second case, proving the claim.
\end{proof}

If $G_a\ne G_c$, we can interchange the letters so that some element fixes $a$ and moves $c$. Lemma~\ref{lem:lower} with $r=1$ already gives strict positivity at every fixed budget and the required lower order for $b>2H$. To obtain a uniform positive bound up to the threshold we must allow an independent set without a common fixed letter.

\begin{lemma}\label{lem:narrow}
If $H\ge2$ and $b\le2H$, then for every $d\ge1$
\[
 \beta_{d-1}\ge
 \begin{cases}
 1/b,& b\le H,\\
 (H-1)/b^2,& H<b\le2H.
 \end{cases}
\]
\end{lemma}
\begin{proof}
Use only letters of an independent set of size $H$, preassigning two copies of each. Again all positions must be assigned by the end. Every letter has a fixed move preserving the other $H-1$, so all its singleton appearances are invisible to one and the same replacement. The replacement is permitted to leave the chosen set. Thus $R\ge\sum s$ where $s$ counts all singleton slots.

Fill the $f$ fresh positions with distinct letters absent from the old part until one supply is exhausted. For $b\le H$ this gives $s\ge f$. For $H<b\le2H$, if fresh positions remain and $w\ge1$ old letters are repeated, put all excess on one repeated letter. Then
\[
 s=H-w\ge H-(b-f)/2\ge Hf/b,
\]
using $b\le2H$. If no old letter is repeated, put the excess on one letter after filling the missing ones, leaving $H-1$ singletons. Thus always $s\ge (H-1)f/b$ in this range. Sum over the path and apply Proposition~\ref{prop:path}.
\end{proof}

\begin{lemma}\label{lem:wide}
For $b>2H$ and sufficiently large $d$, with $m=(b-2H)\lfloor d/2\rfloor$,
\[
 \beta_{d-1}\le\frac{2\nu(1+K)+1+2K}{m}.
\]
\end{lemma}
\begin{proof}
Construct an ordinary tree on $m\ge b$ positions. Keep a labeling of the processed part up to its orbit. Let $S$ be the letters seen at least twice so far, and choose $T\subseteq S$ of size at most $H$ with $\st{T}=\st{S}$. While at least $b$ positions are fresh, take two old occurrences of each letter of $T$ and fill the remaining slots with fresh positions.

When the answer is aligned on $T$, the possible alignments differ by elements of $\st{T}$, which fix $S$ pointwise. We can therefore tell whether all fresh letters belong to $S$, and if so read them uniquely. Give this call full credit at all its positions. After deleting any one position the window still contains every letter of $T$. Any group element realizing a single replacement would fix $T$ and hence the replaced letter, a contradiction.

Otherwise join the representatives of the fresh part and the processed part in at most $K$ extra calls. Withhold all credit for this step. It increases the sum of occurrence counts capped at two, so there are at most $2\nu$ such steps. Read any final remainder in one padded window and join it, also without credit. After every step update the labels, $S$ and $T$.

There are at most $\lfloor d/2\rfloor$ main steps since each takes at least $b-2H$ new positions. Let $v_i$ count the fully credited occurrences at $i$. It is at most $d/2$ and at most $u_i$. The uncredited slots number at most $b(2\nu(1+K)+1+K)$. Lemma~\ref{lem:credit} proves the bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Existence and monotonicity follow from Proposition~\ref{prop:path} and Corollary~\ref{cor:step}. Proposition~\ref{prop:certificate} settles equal stabilizers. For unequal stabilizers $H\ge1$. Lemma~\ref{lem:lower} with $r=1$ gives at least $1/[b(b+(b-2)d/2)]$ for $b\ge2$. This covers $H=1$, $b=2$. Lemma~\ref{lem:narrow} covers the other narrow windows, and Lemma~\ref{lem:wide} gives the matching order above the threshold.
\end{proof}

\subsection{A known stronger bound for partition queries}\label{sec:partition}

For the natural action of $S_k$ with $b=2$, $k\ge2$, one has $\beta_e\ge k-2$ for $e\ge1$. The leading coefficient agrees with the bound stated in \cite[Theorem 1 and Lemma 5]{DMT23} for exactly $k$ classes. We adapt the coloring adversary of Liu and Mukherjee \cite[proof of Theorem 1.2]{LM}, used for faulty queries in \cite[Lemma 5]{DMT23}, to partitions with at most $k$ classes.

Answer unequal whenever the graph of unequal answers would remain $k$-colorable, and equal otherwise. Equal answers are forced by this graph. At a truthful leaf the graph has a unique partition into at most $k$ color classes. For $n>k$ it uses all $k$ colors, since otherwise a class could split. Each bichromatic subgraph is connected, since swapping colors on one component of a disconnected pair changes the partition. The number $P$ of unequal calls therefore satisfies $P\ge(k-1)n-\binom{k}{2}$ by summing the two-color edge bounds. Let $Y$ count equal calls. Recoloring any vertex to any other used color changes the partition. If its old class was a singleton, the result has $k-1$ classes and is still admissible here. Summing \eqref{eq:dpath} over these substitutions gives
\[
 2((k-1)Y+P)\ge(k-1)dn.
\]
An equal call detects all $k-1$ alternatives at either end, and an unequal call detects one at either end. Combining the inequalities gives
\[
 Y+P\ge\frac{dn}{2}+\frac{k-2}{k-1}P
       \ge\frac{dn}{2}+(k-2)n-\frac{k(k-2)}{2}.
\] The role of the general criterion is to cover actions for which comparisons give more than equality and for which this coloring argument is unavailable.

\section{Sharpness for independent regular factors}\label{sec:construction}

We now work with \eqref{eq:product}. The letter $0$ and one letter per nonzero type satisfy Lemma~\ref{lem:lower}. For the matching construction we will prove
\begin{equation}\label{eq:productD}
 D_d(n)=(d+\sig)n/b+O_{r,b,d}(1).
\end{equation}
The cost of a first appearance is crucial. If a nonzero type occurs at least twice in the word, a position seen alone in that type on its first call still needs $d$ later comparisons with its type. When several fresh positions of a type appear together, their first call can already count as one of the $d$. A type occurring only once in the word requires just type information.

\subsection{Completing groups that already have one comparison}

\begin{lemma}\label{lem:initial}
Let $N$ positions of one type be partitioned into groups of size $t$, where $2\le t\le b$. Each group has already occurred together in a call, distinct groups using distinct calls. With at most $(d-1)N/b+O_b(d)$ additional calls they can be connected to a representative of that type after any fewer than $d$ deletions, for $d\ge2$.
\end{lemma}
\begin{proof}
Use $b$ columns and $M=\lfloor N/(bt)\rfloor$ rows of groups. Tie leftover groups directly, position by position, with $d$ copies of each needed pair. If $M<3$, treat everything directly. In the core let $(j,i,s)$ denote slot $1\le s\le t$ of the group in column $j$ and row $i\in\Z/M\Z$. The original group calls, restricted to their groups, form one initial layer. Add $d-1$ layers with shifts $p=0,1$ in alternation, starting at $0$. In each such layer the window for $(i,s)$ is
\begin{equation}\label{eq:shift}
 V_{i,s}^{p}=\{(j,i,s):0\le j<b,\ j\ne1\}
  \cup\{(1,i+p+\mathbf1_{\{s>1\}},s)\}.
\end{equation}
Also tie one position of each slot index $s$ in the core to the representative $d$ times, omitting self-comparisons. All direct links cost $O_b(d)$ calls.

Each kind of layer, including the initial kind, occurs at most $\lfloor d/2\rfloor$ times. As in Lemma~\ref{lem:layer}, choose an intact layer and a different kind losing at most one call. If both are new, for each $s$ the shift difference is one, so the intersection graph has a spanning cycle for that slot. Each slot is tied to the representative.

Otherwise take the initial layer and a new layer of shift $p$, suppressing the superscript. Write $A_i,B_i$ for the initial calls of columns $0,1$. The alternating segments
\[
 A_i,\quad V_{i,1},\quad B_{i+p},\quad V_{i-1,2},\quad A_{i-1}
\]
form one cycle through these two columns of initial calls and the first two slots of new calls. Figure~\ref{fig:cycle} shows the effect of the unit offset in \eqref{eq:shift}. Every other new call meets two cycle nodes, one in each of columns $0,1$. Every remaining initial call in another column meets both $V_{i,1}$ and $V_{i,2}$. Thus deleting at most one node leaves all surviving nodes connected. The intact layer covers the positions, and a direct link to the representative survives whenever needed.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
 old/.style={draw=deep,fill=deep!7,rounded corners=2pt,minimum width=12mm,minimum height=6.5mm,text=deep},
 fresh/.style={draw=accent,fill=accent!8,rounded corners=2pt,minimum width=12mm,minimum height=6.5mm,text=accent}]
 \foreach \i/\row/\prev in {0/0/2,1/2/1,2/1/0}{
  \node[old] (A\i) at (4*\i,1.5) {$A_{\row}$};
  \node[old] (B\i) at (4*\i+2,0) {$B_{\row}$};
  \node[fresh] (V\i) at (4*\i+2,1.5) {$V_{\row,1}$};
  \node[fresh] (W\i) at (4*\i+4,0) {$V_{\prev,2}$};
  \draw[thick,deep] (A\i)--(V\i)--(B\i)--(W\i);
 }
 \draw[thick,accent] (W0)--(A1) (W1)--(A2);
 \draw[thick,accent,rounded corners=4pt] (W2.east)--(13,0)--(13,2.4)--(0,2.4)--(A0.north);
 \node[font=\small,text=accent,fill=white,inner sep=2pt] at (6,2.4) {row indices modulo $3$};
\end{tikzpicture}
\caption{The intersection cycle for $M=3$, $p=0$. Nodes $A,B$ are initial calls and nodes $V$ are new calls. The edge from $B_{i+1}$ to $V_{i,2}$ moves one row backward.}
\label{fig:cycle}
\end{figure}

\subsection{Serving pair comparisons as positions arrive}

Call a position \emph{isolated} if at its first appearance it has nonzero type and is the only entry of that type in the entire call. The term describes this first appearance permanently. To compare isolated positions of a given type online, number them $0,1,\ldots$ in order of discovery, independently for each type.

\begin{lemma}\label{lem:queue}
Let $d\ge2$. On arrival of position $i\ge1$, enqueue $\lfloor d/2\rfloor$ copies of the pair $(i-1,i)$. For odd $d$ enqueue also $(i-3,i)$ if $i-3$ is nonnegative and even. For any final length $L$ the list so generated can be completed with $O(d)$ pair calls to connect all $L$ positions to a representative after fewer than $d$ deletions. Its original length is $dL/2+O(d)$.
\end{lemma}
\begin{proof}
The list length is
\[
 \lfloor d/2\rfloor(L-1)_+ + (d\bmod 2)(\lfloor L/2\rfloor-1)_+.
\]
Take the longest even prefix, of length $M$. For $M<8$ connect each position directly with $d$ repetitions. Otherwise close the path on this prefix to a cycle of multiplicity $\lfloor d/2\rfloor$. For odd $d$, complete the matching from even $i$ to $i+3$ modulo $M$ by the single missing wraparound edge. Link one prefix vertex and the possible single remaining vertex to the representative, using $d$ copies per link and omitting self-comparisons.

Every nontrivial cut crosses the simple cycle at least twice, enough for even $d$. For odd $d$, four crossings suffice since $4\lfloor d/2\rfloor\ge d$. With exactly two crossings the shorter side is a cyclic interval of length at most $M/2$. For a singleton its matching edge crosses. Otherwise the last even vertex in the interval has its successor at distance three outside the interval, since the complementary interval has length at least four. This proves the required cut bound.
\end{proof}

\subsection{How many first appearances are isolated?}

If $b\le2r$, use disjoint full windows of fresh positions. Each creates at most $\min\{r,b\}$ isolated positions. Thus their total $\ell$ in these windows satisfies $\ell\le\sig n$.

Suppose $b>2r$. While at least $b$ positions are fresh, take one pending pair from every nonempty type queue and fill the rest of the window with fresh positions in a fixed order. After the reading, enqueue the tasks of Lemma~\ref{lem:queue} for each new isolated position. A type that supplied a pair cannot create an isolated position in that window. Since a type has at most one isolated arrival per call and arrivals occur only at empty queues, at most $\lceil d/2\rceil$ tasks per type are pending at any time.

Write $T$ for the number of full calls, $L_j$ for the number of isolated positions of type $j$ and $P_j$ for the number of pairs served for it. Then
\[
 P_j=dL_j/2+O(d),\qquad T-P_j\ge L_j,\qquad
 F=bT-2\sum_j P_j,
\]
where $F$ counts the fresh positions processed. In particular $\ell=\sum_j L_j$ satisfies
\begin{align*}
 n\ge F&=(b-2r)T+2\sum_j(T-P_j)\\
 &\ge \left((b-2r)(1+d/2)/r+2\right)\ell-O_{r,b,d}(1).
\end{align*}
Indeed $rT\ge\sum_j(P_j+L_j)$. Inverting the coefficient gives
\begin{equation}\label{eq:isolated}
 \ell\le\sig n+O_{r,b,d}(1)
\end{equation}
in both ranges. No type sequence was assumed in the scheduling rule.

\subsection{Completion and proof of the distance bound}

Read the fewer than $b$ remaining fresh positions by padding if needed. For each nonzero type present choose a representative from the first full call containing that type, or from the tail if necessary. Read its type $d$ times. Such a representative is never attached to an earlier pair. Protect the remaining short tail directly with $d$ calls per position, including comparison with the corresponding representative whenever needed. For the positions first processed in full windows use the following rules.

\begin{enumerate}[leftmargin=*,label=\textup{(\roman*)}]
\item For isolated positions and $b\le2r$, apply Lemma~\ref{lem:layer} separately by type. For $b>2r$, serve the pending tasks and finish the graphs of Lemma~\ref{lem:queue} directly. Every task of a given type uses a separate call. A call serving several types contributes one edge to each of the corresponding graphs, so deleting fewer than $d$ calls deletes fewer than $d$ edges in each graph.
\item For type $0$, use $d-1$ further layers of disjoint windows, padding the last window in each layer when needed.
\item If at least two fresh positions of a nonzero type occur together in a call, take all its fresh positions of that type as a group. This includes a group meeting an old pair of the same type. For each type and group size separately, apply Lemma~\ref{lem:initial}. Its initial calls are distinct within this application.
\item A remaining fresh position of nonzero type was the only fresh position of that type in a call containing an old pair of the same type. Call it attached. For each type, give each attached position $d-1$ requests and pack them $b$ at a time as in Theorem~\ref{th:cover}, treating each position as a separate block. Thus any two meet at most once in the packed calls. Compare bounded leftovers directly to the representative.
\end{enumerate}

Suppose a competing input gives fewer than $d$ differing answers. Delete these calls. All positions have their types fixed since each occurs at least $d$ times, including the protected representatives. Align one representative per nonzero type by left multiplication. Relative elements along surviving paths now fix every position in the first three classes and the tail. Indeed products along a path telescope in order even in a noncommutative group.

If $q\ge1$ attached positions of one type change, their $q$ distinct first calls must all differ since their old pairs consist of aligned isolated positions. Fix one of the changed positions. Among its $d-1$ further checks at most $q-1$ meet another changed position of this type in the packing. Every other check differs by comparison to an aligned position. A packed check has at least one other position because $b\ge2$, and a direct check includes the representative. This accounts for at least $q+(d-1)-(q-1)=d$ distinct differences. The argument requires just one changed type, even when first calls are shared between types.

Each isolated position costs one initial slot and $d$ connection slots up to bounded remainders. In the wide case the old pair slots in the full calls already pay for the corresponding tasks. All other positions use one initial slot and $d-1$ more, up to bounded overhead for the finitely many types, sizes and tails. The total is at most $dn+\ell+O_{r,b,d}(1)$ slots. Together with \eqref{eq:isolated} and Lemma~\ref{lem:lower} this proves \eqref{eq:productD}.

Finally the simulation in Proposition~\ref{prop:path} can use a single padded pair per nonzero type common to the two blocks for each ordinary join. Ordinary recovery of $m$ positions needs at most $2m$ calls by first reading types and then comparing each occurrence to its type representative. Hence the square-root error term is uniform in the orders of the factors. This proves Theorem~\ref{th:product}.

\section{A budget that grows with the word}\label{sec:joint}

The fixed-budget coefficient measures an additive term of order $n$. If the budget grows with $n$, a separate construction determines the leading term without a growth restriction.

\begin{theorem}\label{th:joint}
Uniformly for all integers $e\ge0$ and sufficiently large $n$,
\[
 \left\lceil\frac{dn}{b}\right\rceil\le Q_e(n)
   \le\frac{dn}{b}+O_{b,\nu}\bigl(n+d n^{2/3}\bigr),\qquad d=e+1.
\]
In particular $Q_{e(n)}(n)\sim(e(n)+1)n/b$ whenever $e(n)\to\infty$.
\end{theorem}
\begin{proof}
Use a constant word for the lower bound. Every coordinate must occur $d$ times on its truthful path. For the upper bound put
\[
 m=\lceil n^{1/3}\rceil,\qquad t=\lceil e/n^{1/3}\rceil,\qquad D=\max\{2,d+t\}.
\]
Use blocks of lengths in $[m,2m)$. In each block predict the orbit by ordinary linear reconstruction with $2t+1$ repetitions per call. Reject on a missing majority or impossible transcript. Otherwise read a certificate for the predicted word of distance $D$ as in Proposition~\ref{prop:certificate}. Accept if at most $t$ answers disagree with the prediction. A wrong prediction has at least $D$ true discrepancies, so even $e$ changes leave at least $D-e>t$. Every rejection costs at least $t+1$ errors within the block, since with at most $t$ errors prediction is correct and the check passes.

Rebuild rejected blocks reliably and perform joins with $2e+1$ repetitions per ordinary call. Prediction costs $O((t+1)n)$. The certificates together cost at most $Dn/b+O(Dn/m)$. At most $e/(t+1)\le n^{1/3}$ rejected blocks cost $O(dm n^{1/3})$ to rebuild. Joins cost $O(dn/m)$. Substitution proves the estimate, also for $b=1$ using $D$ unary readings per position in the certificate stage.
\end{proof}

The relative error here is $O(1/d+n^{-1/3})$. After subtracting $dn/b$ and dividing by $n$, the corresponding bound is only $O(1+dn^{-1/3})$. Thus this estimate alone cannot distinguish the three cases in Theorem~\ref{th:main}.

\section{Three different costs at finite length}\label{sec:checks}

The equality of rates in Proposition~\ref{prop:path} leaves room for finite gaps. In fact, whenever there is more than one orbit,
\begin{equation}\label{eq:finitegap}
 Q_e(n)\ge D_d(n)+e .
\end{equation}
Run a correct strategy on truthful inputs and truncate each such path as soon as only one orbit is within $e$ discrepancies. This tree satisfies \eqref{eq:dpath}. On a longest path of length $l\ge D_d(n)$ with input $x$, after $l-1$ answers a second orbit $[y]$ is still possible. Give the next $e$ answers truthfully for $y$. Both $x$ and $y$ remain possible throughout, forcing at least one more call. This is the final ambiguity argument of \cite[Lemma 5]{DMT23}.

\subsection{One regular orbit and one fixed marker}

Take $r=1$ in \eqref{eq:product} and $b=2$. Call a position of the regular orbit \emph{active} and a marker position \emph{blank}. A mixed pair contains one of each. The following calculation applies to every nontrivial finite group $F_1$.

\begin{proposition}\label{prop:finite}
For $n\ge3$ and $d\ge2$,
\begin{equation}\label{eq:pair}
 \max_x\tau_d(x)=\left\lceil\frac{d(n+1)}2\right\rceil,\qquad
 D_d(n)=\left\lceil\frac{dn+\max\{d,\lceil n/2\rceil\}}2\right\rceil .
\end{equation}
In particular $D_2(n)=n+\lceil n/4\rceil$. These are certificate and truthful-path costs.
\end{proposition}
\begin{proof}
\lead{A multigraph for comparisons}
On $k\ge2$ points in any prescribed cyclic order, take $\lfloor d/2\rfloor$ copies of the cycle, counting a two-point cycle as two parallel edges. For odd $d$ add the pairs
\[
 (i,i+\lfloor k/2\rfloor),\qquad 0\le i<\lceil k/2\rceil,
\]
numbering from zero. There are $\lceil dk/2\rceil$ edges. Every cut has at least $d$ crossing edges. For odd $d$, the only case needing an extra edge is a cut crossing the original cycle twice. Its shorter side is an interval of length at most $\lfloor k/2\rfloor$. Every vertex there has a partner outside at cyclic distance $\lfloor k/2\rfloor$. Compare the classical cyclic constructions in \cite{Harary,BMG}. We use parallel edges because repeated calls are allowed.

\lead{Specified word}
With $k\ge2$ active positions, each needs at least $d$ active comparisons. A change of its group element preserves every mixed answer and changes its relation to another active position. Each blank needs at least $d$ occurrences to certify its type. Thus $n-1$ active positions and one blank require $\lceil d(n-1)/2\rceil+d$ calls.

Conversely join the $k$ active positions by the multigraph above. If $s=n-k\ge2$, cover the blanks with $\lceil ds/2\rceil$ calls of the same construction. For $s=1$ use $d$ calls containing that blank. These counts are at most the stated maximum, since rounding the costs of two disjoint groups adds at most one to $\lceil dn/2\rceil$. For $k\le1$ use the graph on all $n$ positions, since types alone determine the orbit. The calls fix all types and keep the active comparisons connected whenever needed after fewer than $d$ deletions.

\lead{Unknown word, lower bound}
The certificate bound already accounts for the term $d$ in the maximum. Put $t=\lceil n/2\rceil$. For $n\ge4$ force the first $t$ calls introducing fresh positions to be mixed. Give two fresh endpoints opposite types, or give a single fresh endpoint the opposite type to its partner. Use the identity for all active entries. Every position must eventually appear. If the $t$ calls cover all positions, $n-t\ge2$ calls introduced two positions each. Otherwise designate a remaining position active. In either case there are at least two active positions. Their $d$ required comparisons per position and the $d$ required occurrences per blank consume $dn$ slots. The active slots of the $t$ mixed calls are additional. For $n=3$ we have $t\le d$, so the certificate bound suffices.

\lead{Unknown word, upper bound}
Start with $\lfloor n/2\rfloor$ disjoint pairs. When $n$ is odd, read the last position with an already seen active position if possible, and with any old position otherwise. The first $t$ calls form disjoint paths. If $k\le1$, extend these paths to a cycle through all positions and use it as the first cycle of the multigraph construction. This costs $\lceil dn/2\rceil$ calls including the initial ones.

If $k\ge2$, embed the initial active edges in a cycle on the $k$ active positions by concatenating their paths and isolated vertices. Complete the active graph at a total cost of $\lceil dk/2\rceil$ active pairs. Each blank has appeared exactly once, since a reused endpoint was active. A lone blank therefore costs $d$ calls in total. If $s=0$ or $s\ge2$, let $c$ be the number of initial mixed pairs. The initial calls involving blanks number $(s+c)/2$. Add $\lceil(d-1)s/2\rceil$ calls on blanks for $s\ge2$ to give each $d-1$ further appearances. Use the same edge construction with parameter $d-1$, using only the extra pairs if $d-1=1$. The total is
\[
 \left\lceil\frac{dk}2\right\rceil+\frac{s+c}2+
 \left\lceil\frac{(d-1)s}2\right\rceil
 =\left\lceil\frac{dn+c}2\right\rceil .
\]
At most one rounded numerator is odd. Since $c\le t$, this proves the bound. All completions are chosen using only the observed types.
\end{proof}

\begin{corollary}\label{cor:five}
At length five for this action, $(\max_{x\in\Om^5}\tau_2(x),D_2(5),Q_1(5))=(6,7,8)$.
\end{corollary}
\begin{proof}
Only $Q_1(5)\le8$ remains by \eqref{eq:finitegap} and \eqref{eq:pair}. First treat positions $1$ to $4$. Read pairs $\{1,2\}$ and $\{3,4\}$. For at most one reported active position repeat both pairs. Otherwise first complete the active cycle, then pair the reported blanks for a second reading, padding a lone blank with an active position. As in Proposition~\ref{prop:finite}, this takes at most five calls. Stop this phase immediately if no word explains the answers truthfully.

If the phase finishes consistently, the distance-two property certifies the orbit of the first four positions. Read position $5$ with an active representative, or with any position if none is active. Two agreeing answers suffice, and a third resolves disagreement. The total is at most eight.

At an inconsistency the error is exhausted. If it occurs by call four, rebuild the first four positions with at most three calls. Read the same two initial pairs again and compare active representatives if both pairs contain active positions. If the first inconsistency occurs on call five, the initial calls reported either two mixed pairs or one mixed and one active pair. The first four calls have already completed a consistent cycle on the reported active positions. Each such position appeared at least twice with consistent type reports, fixing its type. Deleting one possible erroneous edge leaves the cycle connected, fixing their relative elements. Recheck the at most two reported blanks against a confirmed active position. In both cases at most seven calls have been made, and one truthful call now suffices for position $5$.
\end{proof}

\subsection{Independent finite computation}

Each entry below is $(\max_x\tau_d(x),D_d(n),Q_e(n))$ for pair queries. Here $C_2$ acts regularly, $0+C_2$ adds the marker and $S_3$ acts naturally on three letters.
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
$(n,e)$ & $C_2$ & $0+C_2$ & $S_3$\\
\midrule
$(3,1)$ & $(3,3,5)$ & $(4,4,5)$ & $(6,6,7)$\\
$(4,1)$ & $(4,4,6)$ & $(5,5,6)$ & $(7,7,11)$\\
$(5,1)$ & $(5,5,7)$ & $(6,7,8)$ & $(8,9,12)$\\
$(3,2)$ & $(5,5,8)$ & $(6,6,8)$ & $(9,9,11)$\\
\bottomrule
\end{tabular}
\end{center}

Let $A_j$ be the orbits with at most $j$ discrepancies so far. Start with every orbit in each $A_j$, $0\le j\le e$. For a response with fiber $F$ on the chosen window, update by
\[
 A'_j=A_{j-1}\cup(A_j\cap F),\qquad A_{-1}=\varnothing .
\]
Stop at $|A_e|=1$. Otherwise minimize over windows the maximum child cost plus one. For $Q_e$ allow all responses with $A'_e\ne\varnothing$. For $D_d$ require $A_0\cap F\ne\varnothing$, and for a known certificate allow only the specified orbit's response. A call constant on $A_e$ has a legal child with unchanged state and may be omitted. Every other call strictly reduces $\sum_j |A_j|$ on each feasible branch, giving a finite recursion.

The Python program embedded after the document terminator reproduces the table. It also replays the strategy of Corollary~\ref{cor:five} for the marked regular actions of $C_2$ and of the noncommutative group $S_3$, including all one-error histories. The latter action has seven letters and differs from the natural action in the table.

\subsection{What the finite gaps measure}

For one marked regular orbit and fixed $d\ge2$, \eqref{eq:pair} gives a gap of $n/4+O_d(1)$ between the first two costs. The gap between the second and third is at least $e$ and at most $O_d(\sqrt n)$. Thus the linear cost of discovery already arises on truthful paths.

The gap in \eqref{eq:pair} need not increase with $n$. If $n\le 2d$ it vanishes. When $d=3$, for instance, $(\max_x\tau_3(x),D_3(n))$ is $(12,13)$ at $n=7$ and $(14,14)$ at $n=8$. The change comes from rounding. The mixed pairs may raise the unrounded bound without forcing an extra whole call.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.69cm,y=.64cm]
\foreach \k in {0,1,2,3,4} {
  \draw[deep!18] (2.5,\k) -- (21.5,\k);
  \node[anchor=east,font=\small,text=deep] at (2.45,\k) {\k};
}
\foreach \n in {3,...,21}{
  \pgfmathtruncatemacro{\costgap}{ceil((3*\n+max(3,ceil(\n/2)))/2)-ceil(3*(\n+1)/2)}
  \draw[accent,line width=1.25pt] (\n,0)--(\n,\costgap);
  \fill[deep] (\n,\costgap) circle[radius=2.25pt];
  \node[font=\footnotesize,below,text=deep] at (\n,-.12) {\n};
}
\node[font=\small,text=deep,anchor=west] at (2.45,4.68) {$D_3(n)-\max_x\tau_3(x)$};
\node[font=\small,text=deep,anchor=west] at (21.63,-.42) {$n$};
\end{tikzpicture}
\caption{Extra calls on truthful paths for a marked regular orbit with pair queries and $d=3$. The values are computed from Proposition~\ref{prop:finite}.}
\label{fig:gaps}
\end{figure}

The two limits in the paper concern different parts of this comparison. At fixed $e$ one can measure the linear excess in \eqref{eq:meaning}. For a growing budget, Theorem~\ref{th:joint} determines the relative cost of correction, even when an additive term of order $n$ would be invisible at that scale.

\clearpage
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.


\end{document}